\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.16in,vmargin=1.10in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\rows}{[Q]}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sd}{sd}

\title[Local self-duality and unconditional bases]
{Local self-duality and unconditional bases\\ in real Banach spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{}

\begin{document}
\begin{abstract}
Let $X$ be an infinite-dimensional real Banach space such that the
Banach--Mazur distances $d(E,E^*)$ are uniformly bounded over its
finite-dimensional subspaces. We prove that every normalized
unconditional basis of $X$ is equivalent to the unit vector basis of
$\ell_2$. More generally, we obtain a dimension-free estimate for
every finite normalized unconditional basic sequence in $X$.
The proof constructs a subspace of a sum of finitely many sequence
spaces. A trace inequality for real $3\times3$ matrices and a
small-ball estimate give a lower bound for the distance of this
subspace to its dual. The argument allows arbitrary isomorphisms
between a space and its dual.
\end{abstract}
\maketitle

\section{Introduction}

For real normed spaces of the same finite dimension, write
\[
 d(E,F)=\inf_{J:E\to F}\|J\|\,\|J^{-1}\|,
 \qquad \sd(E)=d(E,E^*),
\]
where $J$ runs over linear isomorphisms onto $F$.
The infimum is attained, as is seen by normalizing $\|J\|=1$ and
using compactness. Following Mascioni \cite{Mascioni}, call a Banach
space $X$ \emph{locally self-dual} if
\[
 K(X)=\sup\{\sd(E):E\subset X,\ 1\leq\dim E<\infty\}<\infty .
\]
The question is whether local self-duality forces $X$ to be
isomorphic to a Hilbert space. We address the case of an unconditional
basis. In fact, only the finite sequence being estimated needs to be
unconditional.

A finite basic sequence $(x_i)_{i=1}^n$ is normalized if $\|x_i\|=1$
for each $i$. It has sign constant at most
$U$ if
\[
 \Big\|\sum_i\eps_i a_i x_i\Big\|
 \leq U\Big\|\sum_i a_i x_i\Big\|
 \quad(a_i\in\R,\ \eps_i\in\{-1,1\}).
\]
We use $|\cdot|$ for the Euclidean norm in any coordinate space.

\begin{theorem}\label{thm:main}
Let $X$ be an infinite-dimensional real Banach space with
$K(X)\leq K<\infty$. For every $U\geq1$ there is $C=C(K,U)$
such that every finite normalized basic sequence in $X$ with sign
constant at most $U$ satisfies
\begin{equation}\label{eq:main}
 C^{-1}|a|\leq \Big\|\sum_{i=1}^n a_i x_i\Big\|\leq C|a|
 \qquad(a\in\R^n).
\end{equation}
One may take $C=C_0 U(K^5 U^2)^{3240}$ for an absolute constant
$C_0$.
\end{theorem}

\begin{corollary}\label{cor:basis}
An infinite-dimensional real Banach space with an unconditional
Schauder basis is locally self-dual if and only if it is isomorphic
to $\ell_2$.
\end{corollary}

\begin{proof}
Normalize the basis. Its initial segments have a common sign constant.
By \eqref{eq:main} the map sending the unit vectors of $\ell_2$ to the
normalized basis extends to an isomorphism onto $X$, since its range
is closed and dense. Conversely, an isomorphism onto $\ell_2$ of
distortion $D$ gives $\sd(E)\leq D^2$ for every finite-dimensional
$E$ by restriction, Euclidean duality and transposition.
\end{proof}

\subsection*{Proof strategy and related constructions}
We test a vector in each column of a finite array by several scalar
products. The arrangement of the rows and the condition on assignments
of columns to rows are inspired by D'Ambrosio \cite[Section~3]{DA}
and the subspace-counting constructions of Hamad \cite{Hamad}.
We give all the arguments needed here. The purpose of the array in
this paper is to test a factorization of the identity on the
\emph{dual} through the original space.

There are two points about the order of the choices. First, the
row norms must be fixed before the duality is known. A selection
argument and Euclidean quotients produce rows that work for every
assignment of the columns. Second, the isomorphism and its inverse
can mix all columns. We use one pair of operators throughout the
test. A fixed collection of directions in $\R^3$ detects a contribution
from each diagonal block of their product. Bounded random coefficients
allow us to sum these contributions.

\section{Putting the test space inside the ambient space}
\label{sec:models}

We use only finite-dimensional auxiliary spaces. For $D\geq1$ an
embedding has distortion at most $D$ if the product of its norm and the norm of its
inverse on its range is at most $D$. Throughout, $K(X)\leq K$.
If $W$ embeds in $X$ with distortion at most $D$, then
\begin{equation}\label{eq:transport}
 \sd(W)\leq K D^2.
\end{equation}
Indeed, for an isomorphism $J:W\to F\subset X$ of distortion at most
$D$ and an isomorphism $S:F\to F^*$ of distortion at most $K$, use
$J^*SJ$. We shall also use the fact that $W^*$ embeds into $X$ with
distortion at most $KD$, by mapping it onto $F^*$ via $(J^*)^{-1}$
and then onto $F$ via $S^{-1}$.

\begin{lemma}\label{lem:hilbert}
If $W$ embeds into $X$ with distortion at most $D\geq1$ and $H$ is
Euclidean, then $W\oplus_2 H$ embeds into $X$ with distortion at
most $10D$.
\end{lemma}

\begin{proof}
Choose $J:W\to F\subset X$ with $\|J\|\leq1$ and
$\|J^{-1}\|\leq D$. By compactness and Hahn--Banach there are
finitely many norm-one functionals on $X$ whose absolute values
have maximum at least $\|f\|/2$ at each $f\in F$.
Their common kernel $Z$ is infinite-dimensional. Dvoretzky's theorem
\cite{Dvoretzky} gives $V:H\to Z$ with
$|h|/2\leq\|Vh\|\leq |h|$. If $z=Jw+Vh$, then
\[
 \|Jw\|\leq 2\|z\|,\qquad \|w\|\leq2D\|z\|,
 \qquad |h|\leq 2\|Vh\|\leq6\|z\|.
\]
Thus the addition map has norm at most $\sqrt2$ and inverse norm
at most $\sqrt{4D^2+36}$.
\end{proof}

A norm $p$ on $\R^n$ is \emph{absolute} if it is invariant under
coordinate sign changes. All coordinate multipliers of modulus at
most one are then contractions, by convexity. In particular,
coordinatewise domination in absolute value implies domination in
norm. We identify the dual with the same coordinate space using
the usual pairing and write $p^*$ for its norm. This norm is again
absolute. On a coordinate subspace the dual of the restricted norm
is the restriction of $p^*$, since the coordinate projection is
contractive. A norm is called normalized if $p(e_i)=1$ for every
coordinate vector. For an absolute norm this also gives $p^*(e_i)=1$.

Fix $Q=80$ and put $\rows=\{1,\ldots,Q\}$. Let $q_1,\ldots,q_Q$
be restrictions of an absolute norm $p$ to pairwise disjoint sets
of coordinates, each indexed by the same nonempty finite set $I$.
For positive $t_r,A_r$ define
\begin{equation}\label{eq:B}
 B_r(z)=\inf_{u+v=z}
   \left(t_r^{-2}q_r(u)^2+A_r^2|v|^2\right)^{1/2},
 \qquad
 Y=\left(\bigoplus_{r=1}^Q(\R^I,B_r)\right)_2 .
\end{equation}
Each $B_r$ is an absolute norm. It is the quotient norm for the
addition map, whose adjoint is the diagonal map. In particular,
\begin{equation}\label{eq:Bdual}
 B_r^*(a)^2=t_r^2 q_r^*(a)^2+A_r^{-2}|a|^2 .
\end{equation}

\begin{lemma}\label{lem:realize}
Suppose $(\R^n,p^*)$ embeds in $X$ with distortion at most $D$.
Every nonzero subspace $N$ of the space $Y$ in \eqref{eq:B} satisfies
\[
 \sd(N)\leq 100 Q^2 K^3 D^2 .
\]
The bound is independent of the parameters $t_r,A_r$.
\end{lemma}

\begin{proof}
Let $\iota_r$ place coordinates on the set defining $q_r$, extending
by zero elsewhere. For any $(b_r)$, disjointness and contractive
coordinate projections give
\[
 \max_r q_r^*(b_r)\leq p^*\Big(\sum_r\iota_r b_r\Big)
 \leq \sum_r q_r^*(b_r).
\]
Hence the middle expression is between $Q^{-1/2}$ and $Q^{1/2}$
times $(\sum_r q_r^*(b_r)^2)^{1/2}$. By \eqref{eq:Bdual} the map
\[
 (a_r)_r\longmapsto
 \left(\sum_r\iota_r(t_r a_r),\ (A_r^{-1}a_r)_r\right)
\]
embeds $Y^*$ in $(\R^n,p^*)\oplus_2\ell_2^{Q|I|}$ with distortion
at most $Q$. Lemma~\ref{lem:hilbert} embeds $Y^*$ in $X$ with
distortion at most $10QD$. Applying the dual embedding observation
to $Y^*$ embeds $Y=Y^{**}$ in $X$ with distortion at most $10QDK$.
Restrict this embedding to $N$ and apply \eqref{eq:transport}.
\end{proof}

\section{Choosing the rows before the isomorphism}
\label{sec:rows}

For a norm $p$ set $\Lambda(p)=\max_{|x|=1}p(x)$. We first record
an elementary observation. If $p$ is normalized and absolute, we
can take a maximizer $x\geq0$. Then
\begin{equation}\label{eq:contact}
 p^*(x)=1/\Lambda(p),\qquad \max_i x_i\leq 1/\Lambda(p).
\end{equation}
Indeed, if $p^*(h)=1$ and $\pair{h}{x}=\Lambda(p)$, then
$|h|\leq\Lambda(p)$ by $p\leq\Lambda(p)|\cdot|$. Equality in
Cauchy--Schwarz gives $h=\Lambda(p)x$. Now $|h_i|\leq p(e_i)=1$.
This observation applies on every coordinate restriction.

\begin{lemma}\label{lem:select}
There is an absolute constant $C_1$ with the following property.
Suppose $L\geq2$ and $p$ is a normalized absolute norm on $\R^n$
with
\[
 \Lambda(p)\geq C_1 L^{Q(Q+1)/2}.
\]
There are disjoint coordinate restrictions $q_r$, a common column
set $I$, and parameters in \eqref{eq:B} such that for every map
$\sigma:I\to\rows$ there exist $r\in\rows$ and $c\in\R^I$
satisfying
\begin{equation}\label{eq:sep}
 c\geq0,\quad |c|=1,\quad \supp c\subseteq\sigma^{-1}(r),
 \qquad B_r^*(c)\max_{s\ne r} B_s(c)\leq\frac{\sqrt2}{L}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{A common measure on the columns.}
Write $\Lambda=\Lambda(p)$ and take $x$ as in \eqref{eq:contact}.
Relabel the coordinates of both $p$ and $x$ so that $x$ is
nonincreasing. This is only a change of notation. Group the
coordinates into successive $Q$-tuples and retain the indices
$I'=\{i:Qi\leq n,\ x_{Qi}>0\}$. Put $W=\sum_{i\in I'}x_{Qi}^2$.
The first tuple contributes at most $Q/\Lambda^2$ to $|x|^2$.
Each subsequent tuple, including a possible incomplete last one,
contributes at most $Q$ times the squared last entry of the preceding
tuple. Thus $1\leq Q/\Lambda^2+QW$, so $W\geq1/(2Q)$ provided
$\Lambda\geq\sqrt{2Q}$.

For $i\in I'$ put $f_i=x_{Qi}/\sqrt W$ and define a probability
measure by $\mu(\{i\})=f_i^2$. For $j\in\rows$ let $p_j$ be the
restriction of $p$ to the coordinates $Q(i-1)+j$, $i\in I'$.
By monotonicity on the dual and \eqref{eq:contact},
\[
 p_j^*(f)\leq \frac{1}{\Lambda\sqrt W}
 \leq\frac{\sqrt{2Q}}{\Lambda}.
\]
For every nonempty $A\subseteq I'$ write $f_A$ for the restriction
extended by zero. Pairing $f_A$ with itself gives
\begin{equation}\label{eq:allrows}
 \Lambda(p_j|_A)\geq\frac{p_j(f_A)}{|f_A|}
 \geq \frac{\Lambda\sqrt{\mu(A)}}{\sqrt{2Q}}
 \qquad(j\in\rows).
\end{equation}

\emph{The scales.}
Take $A_r=L^r$, $t_1=1$, $D_r=A_rt_r$, and $t_{r+1}=2D_r$ for
$r<Q$. In particular $D_Q=2^{Q-1}L^{Q(Q+1)/2}$. Define numbers
in reverse order by
\[
 \rho_r=Q^{-1}\prod_{s=r+1}^Q\rho_s^Q,\qquad
 \delta=\prod_{s=1}^Q\rho_s^Q ,
\]
where the empty product is one. Take $C_1=2^{Q-1}\sqrt{2Q/\delta}$.
Then \eqref{eq:allrows} is at least $D_Q$ whenever $\mu(A)\geq\delta$.

\emph{A choice on a single set.}
At step $r$ let $J$ be the nonempty set of rows still available.
Say that $j\in J$ works on $A$ if a nonnegative Euclidean unit
vector $c$ supported on $A$ satisfies
\begin{equation}\label{eq:works}
 p_j^*(c)\leq D_r^{-1},\qquad
 p_l(c)\leq 2D_r\quad(l\in J).
\end{equation}
At least one $j\in J$ works on each $A$ with $\mu(A)\geq\delta$.
To see this, add its coordinates one at a time to an initially
empty set $B$ until $\max_{l\in J}\Lambda(p_l|_B)$ first reaches
$D_r$, taking the initial maximum to be zero. The maximum at this
step is at most $\sqrt{D_r^2+1}$, since adding a normalized
coordinate bounds the new norm on a unit vector $(z,a)$ by
$D_r|z|+|a|$. Choose a row attaining the maximum and a nonnegative
maximizer on $B$. Formula \eqref{eq:contact} on $B$ gives the first
inequality in \eqref{eq:works}, since extension by zero preserves
the dual norm. The bound on the maximum gives the second.

\emph{A choice for every assignment.}
Start with the column set $E=I'$ and all rows available. At step
$r$, keep $J$ fixed while testing its members in turn. If the
candidate $j$ works on every $A\subseteq E$ with
$\mu(A)\geq\rho_r\mu(E)$, select it. Otherwise replace $E$ by a
set $A$ witnessing failure and continue with the next candidate.
Failure on a set persists on all its subsets. If every candidate
failed, the last set would still have mass at least $\delta$,
since there are at most $Q$ reductions at any step. This contradicts
the single-set choice above.

Record the selected row $j_r$ and the current set $E_r=E$, then
remove $j_r$ from $J$ and proceed. At the end put $I=E_Q$ and
$q_r=p_{j_r}|_I$. For each $r$,
\[
 \frac{\mu(I)}{Q}\geq
 \frac{\mu(E_r)}{Q}\prod_{s>r}\rho_s^Q
 =\rho_r\mu(E_r).
\]
Consequently any $A\subseteq I$ of mass at least $\mu(I)/Q$
admits a vector as in \eqref{eq:works} for row $j_r$ at step $r$.
In particular, given $\sigma$, take $r$ with
$\mu(\sigma^{-1}(r))\geq\mu(I)/Q$ and use that set for $A$.

For the resulting $c$, \eqref{eq:Bdual} gives
$B_r^*(c)\leq\sqrt2/A_r$. For $s<r$, the choice $v=c$ in
\eqref{eq:B} gives $B_s(c)\leq A_s\leq A_r/L$. For $s>r$ the row
$j_s$ was still available at step $r$, hence
$B_s(c)\leq q_s(c)/t_s\leq 2D_r/t_s\leq1$.
Since $A_r/L\geq1$, this proves \eqref{eq:sep}.
\end{proof}

\section{A trace inequality in dimension three}
\label{sec:trace}

Fix unit vectors $u_1,\ldots,u_Q\in\R^3$ with the following two
properties.
\begin{enumerate}
\item Every three distinct $u_r$ are linearly independent.
\item For any nine ordered pairs $(s_k,r_k)$ with all eighteen
indices distinct, the matrices $u_{s_k}u_{r_k}^{\mathsf T}$ form
a basis of the real $3\times3$ matrices.
\end{enumerate}
Such a choice exists. Before normalization each condition is the
nonvanishing of a determinant polynomial. Each polynomial in the
second condition is nonzero because one can prescribe the vectors
at the eighteen distinct indices to give the nine matrix units.
The first condition is equally immediate. The finite product is a
nonzero real polynomial, and normalization preserves both properties.

Let $P_r$ denote orthogonal projection onto $u_r^\perp$ and put
\[
 \mathcal W(z)=
 \{w\in\R^3:|\pair{u_s}{w}|\leq|\pair{u_s}{z}|
                    \text{ for all }s\in\rows\}.
\]
This is a compact symmetric set since the $u_s$ span $\R^3$.
It contains $z$ and satisfies $\mathcal W(a z)=a\mathcal W(z)$
for every real $a$.

\begin{lemma}\label{lem:trace}
There is a constant $C_2$ depending only on the fixed vectors such
that for any two real $3\times3$ matrices $S,T$,
\begin{equation}\label{eq:trace}
 |\tr(ST)|\leq C_2\sum_{r=1}^Q
       \max_{w\in\mathcal W(Tu_r)} |P_r S w|.
\end{equation}
\end{lemma}

\begin{proof}
Otherwise, by scaling $S$ and $T$ separately we obtain sequences
$S_k,T_k$ such that $\tr(S_kT_k)=3$, $\|T_k\|_{\op}=1$ and the
sum on the right tends to zero. Since $T_ku_r\in\mathcal W(T_ku_r)$,
we have $P_r S_kT_k u_r\to0$ for every $r$. The seminorm
\[
 M\longmapsto\sum_r |P_r M u_r|
\]
has precisely the scalar matrices as its kernel. Indeed, the first
three directions form an eigenbasis for a matrix in the kernel,
and the fourth is an eigenvector with every coordinate in this
basis nonzero. The seminorm is therefore a norm on the trace-zero
matrices. Applying this to $S_kT_k-\Id$ gives $S_kT_k\to\Id$.
In particular $T_k$ is eventually invertible.

Passing to a subsequence we may suppose that $T_k\to T_0$ with
$\|T_0\|_{\op}=1$ and
\[
 v_{s,k}=\frac{T_k^{\mathsf T}u_s}{|T_k^{\mathsf T}u_s|}
       \longrightarrow v_s\qquad(s\in\rows).
\]
For each $r$ at least two of the $v_s$ must be perpendicular to
$u_r$. Indeed, if there were at most one such index, choose a unit
vector $z_k$ perpendicular to $u_r$ and also to $v_{s,k}$ for
that exceptional index, if present. For all remaining indices
$|\pair{v_{s,k}}{u_r}|$ is bounded below by some $a>0$ for large
$k$. Then $a T_k z_k\in\mathcal W(T_k u_r)$, whereas
$|P_r S_k(aT_k z_k)|\to a$, a contradiction.

Draw an edge $s\to r$ when $v_s\perp u_r$. Each vertex has
indegree at least two and outdegree at most two, by the first
property of the directions. Counting the edges shows that both
degrees are exactly two. Each edge gives
\[
 u_s^{\mathsf T}T_0 u_r
   =\lim_k |T_k^{\mathsf T}u_s|\pair{v_{s,k}}{u_r}=0 .
\]
Deleting loops leaves at least $Q=80$ edges. Greedily selecting
an edge and removing all edges incident to either endpoint deletes
at most eight edges per selection. Thus we can select nine edges
with eighteen distinct endpoints. The second property forces
$T_0=0$ by the matrix inner product, a contradiction.
\end{proof}

\section{Testing a single duality on all columns}
\label{sec:array}

We first give an elementary probabilistic estimate. The boundedness
of the random coefficients will control the dual norm pointwise.
The small-ball bound will be used for only $Q$ scalar forms at a time.

\begin{lemma}\label{lem:random}
Let $I$ be a nonempty finite set.
\begin{enumerate}
\item For independent uniform signs $\eps=(\eps_t)_{t\in I}$ and
any real matrix $M$ with columns indexed by $I$,
\begin{equation}\label{eq:khin}
 \E |M\eps|\geq 3^{-1/2}\|M\|_{\HS},
 \qquad \|M\|_{\HS}^2=\tr(M^{\mathsf T}M).
\end{equation}
\item There is a random vector $\xi\in[-1,1]^I$ and a number
$a>0$ depending only on $Q$ such that
\begin{equation}\label{eq:small}
 \Prob\{|\pair{b}{\xi}|<a|b|\}\leq \frac{1}{2Q}
 \qquad(0\ne b\in\R^I).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding moments gives
$\E\pair{b}{\eps}^2=|b|^2$ and
$\E\pair{b}{\eps}^4\leq3|b|^4$.
For $Z=|M\eps|$ this gives $\E Z^2=\|M\|_{\HS}^2$ and
$\E Z^4\leq 3\|M\|_{\HS}^4$ by Cauchy--Schwarz on pairs of
rows. Now use $\E Z^2\leq(\E Z)^{2/3}(\E Z^4)^{1/3}$.

For $|b|=1$, split the second moment at $|\pair{b}{\eps}|=1/\sqrt2$.
The part above or at the threshold is at least $1/2$, so
Cauchy--Schwarz and the fourth moment give
$\Prob\{|\pair{b}{\eps}|\geq1/\sqrt2\}\geq1/12$.
Choose $m$ with $(11/12)^m\leq1/(4Q)$. Take $m$ independent
sign vectors $\eps^{(k)}$ and, independently, $m$ independent
uniform variables $\theta_k$ on $[-1,1]$. Put
\[
 \xi=m^{-1}\sum_{k=1}^m\theta_k\eps^{(k)}.
\]
Except on an event of probability at most $1/(4Q)$, there is some
$k$ with $|\pair{b}{\eps^{(k)}}|\geq1/\sqrt2$. Conditional on
the signs, use the first such $k$ and fix the other $\theta_l$.
The conditional probability of $|\pair{b}{\xi}|<a$ is at most
$\sqrt2\,m a$ by the length of an interval. Taking
$a=(4\sqrt2\,m Q)^{-1}$ and using homogeneity proves
\eqref{eq:small}.
\end{proof}

Given arbitrary absolute row norms $B_1,\ldots,B_Q$ on $\R^I$,
let $N$ be the space of arrays $x=(x_t)_{t\in I}$, $x_t\in\R^3$,
with norm
\begin{equation}\label{eq:N}
 \|x\|_N^2=\sum_{s=1}^Q B_s(R_s x)^2,\qquad
 R_s x=(\pair{u_s}{x_t})_{t\in I}.
\end{equation}
The map $x\mapsto(R_s x)_s$ embeds $N$ isometrically into the
Euclidean sum of the row spaces. Identify $N^*$ with the same
arrays via $\pair{y}{x}=\sum_t\pair{y_t}{x_t}$. Since each $R_s$
is contractive into its row space, its adjoint satisfies
\begin{equation}\label{eq:adjoint}
 \|(b_t u_s)_{t\in I}\|_{N^*}\leq B_s^*(b).
\end{equation}

\begin{proposition}\label{prop:test}
Suppose the row norms satisfy \eqref{eq:sep} for every assignment
$\sigma:I\to\rows$. For the space in \eqref{eq:N},
\[
                  \sd(N)\geq c_* L
\]
with a constant $c_*>0$ depending only on the fixed directions
and $Q$.
\end{proposition}

\begin{proof}
Fix an arbitrary isomorphism $T:N^*\to N$ and put $S=T^{-1}$.
Write $T_{jt}$ and $S_{tj}$ for their $3\times3$ blocks. For each
$t$ the $t$-th diagonal block of $ST$ gives
\[
                    \sum_{j\in I} S_{tj}T_{jt}=\Id_{\R^3}.
\]

\emph{Assigning a row to each column.}
Taking traces and applying Lemma~\ref{lem:trace} to each summand
gives
\[
 3\leq C_2\sum_{s=1}^Q\sum_{j\in I}
      \max_{w\in\mathcal W(T_{jt}u_s)}|P_s S_{tj} w|.
\]
Choose a row $\sigma(t)$ whose inner sum is at least $3/(Q C_2)$,
and maximize in each of its terms. In an orthonormal basis of the
two-dimensional space $u_{\sigma(t)}^\perp$, at least one of the
two sums of absolute components is at least half the sum of the
lengths. Take this basis vector as $v_t$ and change the sign of
each maximizing vector separately. We obtain
\begin{equation}\label{eq:wt}
 \begin{gathered}
 |v_t|=1,\quad v_t\perp u_{\sigma(t)},\qquad
 w_{jt}\in\mathcal W(T_{jt}u_{\sigma(t)}),\\
 \sum_{j\in I}\pair{S_{tj}w_{jt}}{v_t}
 \geq b_0,\qquad b_0=\frac{3}{2 Q C_2}.
 \end{gathered}
\end{equation}
Apply \eqref{eq:sep} to this assignment and fix the resulting
$r,c$. From now on all sums over $t$ may be restricted to
$J=\supp c$, where $\sigma(t)=r$.

\emph{The upper estimate.}
Take $\xi$ as in Lemma~\ref{lem:random} on $J$, and independently
take a vector $\eps$ of uniform independent signs on $J$.
Extend all inputs supported on $J$ by zero. Define
\[
 z=T((\xi_t c_t u_r)_t),\qquad y=(\eps_t c_t v_t)_t .
\]
By \eqref{eq:adjoint} and absoluteness,
$\|z\|_N\leq\|T\|B_r^*(c)$. Also $R_r y=0$, and each other
row is dominated in modulus by $c$. Hence
$\|y\|_N\leq\sqrt Q\max_{s\ne r}B_s(c)$.
Whenever $w=(w_j)_j$ satisfies $w_j\in\mathcal W(z_j)$ for all
$j$, every row of $w$ is dominated in modulus by the corresponding
row of $z$. Therefore, even if $w$ depends on both random vectors,
\begin{equation}\label{eq:upper}
 |\pair{S w}{y}|
 \leq\|S\|\|T\|\sqrt Q\, B_r^*(c)\max_{s\ne r}B_s(c)
 \leq\frac{\sqrt{2Q}}{L}\|S\|\|T\|.
\end{equation}

\emph{Choosing $w$ and estimating the same pairing from below.}
For each $j\in I$ introduce two $3\times |J|$ matrices by their
columns,
\[
 C_j=(c_t w_{jt})_{t\in J},\qquad
 D_j=(c_t S_{tj}^{\mathsf T}v_t)_{t\in J}.
\]
Then $\pair{S w}{y}=\sum_j\pair{w_j}{D_j\eps}$.
Let $G_j$ be the event that, simultaneously for all $s\in\rows$,
\begin{equation}\label{eq:good}
 |\pair{u_s}{z_j}|\geq
 a\left(\sum_{t\in J}c_t^2|\pair{u_s}{T_{jt}u_r}|^2\right)^{1/2}.
\end{equation}
Since $z_j=\sum_{t\in J}\xi_t c_t T_{jt}u_r$, the union bound
and \eqref{eq:small} give $\Prob(G_j)\geq1/2$. Zero coefficient
vectors impose no condition. This probability bound is separate
for each $j$.

On $G_j$ we have $a C_j h\in\mathcal W(z_j)$ for every
$h\in\R^J$ with $|h|\leq1$. Indeed, Cauchy--Schwarz bounds
$|\pair{u_s}{a C_jh}|$ by the right side of \eqref{eq:good},
using $w_{jt}\in\mathcal W(T_{jt}u_r)$. Write $M_j=C_j^{\mathsf T}D_j$
and set
\[
 h_j=\begin{cases}
 M_j\eps/|M_j\eps| &\text{if }M_j\eps\ne0,\\
 0 &\text{otherwise},
 \end{cases}
 \qquad
 w_j=\mathbf 1_{G_j}\, a C_j h_j .
\]
This choice is admissible in \eqref{eq:upper} for every outcome.
The event $G_j$ depends only on $\xi$. Independence from $\eps$
and \eqref{eq:khin} yield
\begin{align*}
 \E\pair{S w}{y}
 &=a\sum_j \Prob(G_j)\,\E |M_j\eps|\\
 &\geq \frac{a}{2\sqrt3}\sum_j\|M_j\|_{\HS}
 \geq \frac{a}{6}\sum_j|\tr M_j|.
\end{align*}
The last step uses $\rank M_j\leq3$ and
$|\tr M_j|\leq\sqrt{\rank M_j}\|M_j\|_{\HS}$, by summing
singular values. Finally, \eqref{eq:wt} gives
\[
 \sum_j\tr M_j
 =\sum_{t\in J}c_t^2\sum_j\pair{S_{tj}w_{jt}}{v_t}
 \geq b_0\sum_{t\in J}c_t^2=b_0 .
\]
Comparison with \eqref{eq:upper} shows
$\|S\|\|T\|\geq c_* L$ for $c_*=a b_0/(6\sqrt{2Q})$.
Taking the infimum over $T$ proves the assertion.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Let $(x_i)_{i=1}^n$ be as in the theorem.
Define a normalized absolute norm on $\R^n$ by
\[
 p_0(a)=\max_{\eps_i=\pm1}\Big\|\sum_i\eps_i a_i x_i\Big\|.
\]
By hypothesis,
\begin{equation}\label{eq:renorm}
 \Big\|\sum_i a_i x_i\Big\|\leq p_0(a)
 \leq U\Big\|\sum_i a_i x_i\Big\|.
\end{equation}
Thus $(\R^n,p_0)$ embeds in $X$ with distortion at most $U$.
Its dual embeds with distortion at most $KU$ by the observation
preceding Lemma~\ref{lem:hilbert}. In particular, for either choice
$p=p_0$ or $p=p_0^*$, the norm $p$ is normalized and absolute
and $(\R^n,p^*)$ embeds in $X$ with distortion at most $KU$.

Put $L=(2+100Q^2/c_*)K^5U^2$. If for either choice of $p$ we had
$\Lambda(p)\geq C_1 L^{Q(Q+1)/2}$, Lemma~\ref{lem:select} would
give row norms satisfying \eqref{eq:sep}. The associated space $N$
of \eqref{eq:N} is isometric to a subspace of $Y$ in \eqref{eq:B}.
Proposition~\ref{prop:test} and Lemma~\ref{lem:realize} would give
\[
 c_* L\leq \sd(N)\leq100Q^2 K^3(KU)^2,
\]
contrary to the choice of $L$. Hence both $\Lambda(p_0)$ and
$\Lambda(p_0^*)$ are bounded by $D_0=C_1L^{3240}$.
Since $|a|^2\leq p_0(a)p_0^*(a)$, we obtain
\[
 D_0^{-1}|a|\leq p_0(a)\leq D_0|a|.
\]
Combining this with \eqref{eq:renorm} proves \eqref{eq:main} with
$C=UD_0$. \hfill$\square$

\begin{remark}
The exponent comes from the number of rows and the successive
choices of the thresholds. No attempt has been made to optimize it.
The unconditionality assumption enters through the contractive
coordinate restrictions, the common measure in
Lemma~\ref{lem:select}, and the coordinatewise estimates in
Proposition~\ref{prop:test}. The argument leaves the general
local self-duality question open.
\end{remark}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.


\begin{thebibliography}{9}

\bibitem{DA}
I.~D'Ambrosio,
\emph{Every separable non-Hilbertian Banach space is ergodic},
preprint (2026), \href{https://hexagonmath.org/2612.08925v1}{Hexagon Math 2612.08925v1}.

\bibitem{Dvoretzky}
A.~Dvoretzky,
\emph{Some results on convex bodies and Banach spaces},
in \emph{Proceedings of the International Symposium on Linear Spaces}
(Jerusalem, 1960), Jerusalem Academic Press, Jerusalem, and Pergamon
Press, Oxford, 1961, pp.~123--160.

\bibitem{Hamad}
S.~Hamad,
\emph{On Godefroy's subspace counting problem},
preprint (2026), \href{https://hexagonmath.org/2612.06368v1}{Hexagon Math 2612.06368v1}.

\bibitem{Mascioni}
V.~Mascioni,
\emph{On Banach spaces isomorphic to their duals},
Houston J. Math. \textbf{19} (1993), no.~1, 27--38.

\end{thebibliography}
\end{document}